\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,tabularx,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{url}
\usepackage{graphicx}
\hypersetup{hidelinks,pdftitle={Free test masses after gravitational-wave memory},pdfauthor={Alexander Ross Cohen}}
\AtBeginDocument{\hypersetup{hidelinks}}
\colorlet{blue}{black}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Hc}{\mathcal{H}}
\newcommand{\dn}{\partial_n}
\newcommand{\offs}{\mathcal{D}}
\newcommand{\strn}{\mathcal{S}}
\DeclareUrlCommand\lean{\urlstyle{tt}}
\DeclareUrlCommand\post{\urlstyle{tt}}
\begin{document}

\title[Free test masses after gravitational-wave memory]{Free test masses after gravitational-wave memory: in flat space and in an expanding universe their separation does not follow the projected strain, with Lean proofs}

\author*[1]{\fnm{Alexander Ross} \sur{Cohen}}\email{alexander.ross.cohen@gmail.com}
\affil*[1]{\orgname{Other Mindset Lab LLC}, \orgaddress{\city{Washington}, \state{DC}, \country{USA}}. ORCID: \href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}}
\makeatletter\gdef\@presentaddresstext{\vskip-16pt Preprint, 2 January 2027, revised 3 January 2027. DOI: 10.5281/zenodo.25898957. Not peer reviewed. CC BY 4.0.}\global\presentaddresstrue\makeatother

\abstract{A burst of gravitational waves can leave freely falling test masses with a lasting displacement, the memory, and also with a relative velocity. The velocity is known to be of higher order in the inverse distance $1/r$. We compute both for the memory produced by the radiated energy itself, at finite distance, to first order in that energy, in a spatially flat universe of dust and a cosmological constant. The metric that initially comoving free masses carry is given in closed form in terms of one retarded potential; its source is radiation, dust, and a remnant that loses the radiated energy, and all Einstein equations hold. The observable is the tangential shear of a ring of free masses with the Hubble flow divided out. At arrival it equals the projected transverse-traceless strain. Just after, it changes at the relative rate $\kappa(1/r-\mathcal H_e)-\mathcal H_f+\frac12\int_{\eta_e}^{\eta_f}(a''/a)\,d\eta$ in conformal time, where $r$ is the comoving distance, $\mathcal H_e$ and $\mathcal H_f$ are the conformal Hubble rates at emission $\eta_e$ and arrival $\eta_f$, and $\kappa$ is a mean over the emission pattern. For the projected strain, $1/r$ is replaced by $-1/r$. In flat space the shear is $1+\kappa u/r$ times its value at arrival at every later time $u$ within the linear theory; its velocity was derived in 2022 for two opposite null particles, and for bursts in vacuum it is contained in a result of 2026. The strain at a fixed point decays, as published in 2025. The two are different observables. For the $l=|m|=2$ emission pattern of a binary, $\Omega_m=0.3$ and arrival today, the shear at first grows for sources nearer than $z=1.11$ (seen edge-on) to $z=1.18$ (near the axis) and shrinks for more distant ones, by at most $1.9$ (edge-on) to $2.3$ (near the axis) parts in $10^{9}$ in ten years for $0.5\le z\le10$. For other patterns the sign and the size can differ. Several central statements are proved in Lean~4. Part of the limit of a short burst, the sum over directions for a general pattern and the late matter era are derived on paper. The work was produced by AI systems, and no human specialist has reviewed it.}

\maketitle

\section{Introduction}\label{sec:intro}

A burst of gravitational waves leaves a lasting change in the separation of freely falling test masses, the \emph{memory}. Part of it comes from the energy of the waves themselves~\cite{Chr91,WW91,Thorne92}: radiated energy that streams outwards acts as a source of a further, non-oscillating strain. Two questions about this effect are usually answered together. What is the offset when the burst arrives? And what becomes of it afterwards?

The first has a clear answer. In flat space the offset is the TT part of the strain sourced by the outgoing energy. In a spatially flat expanding universe Tolish and Wald~\cite{TW16} prove, for point particles that meet at one event, that the offset is $(1+z)$ times its flat value at equal luminosity distance, whatever the expansion history, and that the part of the field that travels inside the light cone contributes nothing to it. Bieri, Garfinkle and Yunes~\cite{BGY17} find the redshift factor, together with lensing, for a universe with a cosmological constant.

The second question has been studied for the strain. For a null energy flux in a universe with matter and a cosmological constant, Jokela, Kajantie and Sarkkinen~\cite{JKS22} compute the TT strain, with the projection taken along the direction to the observer. They find that the part that is constant after the merger signal has passed is accompanied by a negative part that grows in size. In flat space Caldwell~\cite{Cal25} gives the strain of a burst with quadrupole emission in closed form at all later times, and concludes that the memory vanishes at late times.

A projected strain is a field at a point. It equals the relative offset of two free masses as long as the observation is short compared with the light travel time $r$ from the source and with the Hubble time. This paper asks what the masses do beyond that.

Part of the answer is known. After a burst, initially comoving masses can keep a relative velocity, and then their displacement goes on changing with the time of observation; Flanagan, Grant, Harte and Nichols~\cite{FGHN19} say this explicitly, define the relative velocity as a persistent observable, and list its size in linearized gravity as $1/r^2$, one order below the displacement. Mackewicz and Hogan~\cite{MH22} derived it in 2022 at finite distance for a mass at rest in flat space that decays into two null particles moving in opposite directions: they give the displacement, the relative velocity, and the end of the tidal acceleration behind the shell. For bursts in vacuum the velocity is also contained in a result published by Cheng~\cite{Che26} in November 2026. What we add is the calculation for a shell of radiated energy with a general emission pattern, the source of the nonlinear memory: the later separation in flat space with its dependence on the pattern, the same effect in an expanding universe with dust and $\Lambda$, and formal proofs. In flat space our result agrees with both earlier ones (Section~\ref{sec:flat}). The result differs from the projected strain already in the first correction (Fig.~\ref{fig:drift}). This is a difference between two observables, the motion of given masses and the field at a given point, and not a correction to the strain.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig-drift.pdf}
\caption{The separation of free masses and the projected strain are different observables after the memory has arrived. \textbf{a}, Flat space, a short burst with $l=|m|=2$ emission seen edge-on. Solid: the offset of free masses, $1+\kappa u/r$ with $\kappa=33/17$ (Theorem~\ref{thm:flat}). Dashed: the projected strain, which is the persistence function of~\cite{Cal25}. Both are divided by their common value at arrival. \textbf{b}, The same emission pattern in a spatially flat universe with $\Omega_m=0.3$, arrival today: the relative rate just after arrival, in units of $H_0$, for the separation (solid, Eq.~\eqref{eq:R}) and the projected strain (dashed, Eq.~\eqref{eq:RS}). Thick lines: edge-on, $\kappa=33/17$. Thin lines: the limit of a line of sight near the axis, $\kappa=7/3$; on the axis itself the offset is zero, and $\kappa$ is the limit of a ratio of two integrals that both vanish there. All curves are relative changes within the linear theory.}\label{fig:drift}
\end{figure}

\subsection{Results}
Conformal time is $\eta$, $a(\eta)$ is the scale factor, $\Hc=a'/a$, and $u$ is the conformal time since arrival.
\begin{enumerate}[leftmargin=*]
\item \emph{The metric that free masses carry} (Section~\ref{sec:F}). In coordinates in which free, initially comoving masses stay at rest, the perturbation caused by a null burst in flat dust plus $\Lambda$ is given in closed form by one retarded potential $S$ and two time integrals of it, for all components (Eq.~\eqref{eq:F}).
\item \emph{The rate after arrival} (Section~\ref{sec:rate}). The relative rate of change of the separation is
\begin{equation}\label{eq:R}
R=\kappa\Bigl(\frac1r-\Hc_e\Bigr)-\Hc_f+\frac12\int_{\eta_e}^{\eta_f}\frac{a''}{a}\,d\eta ,
\end{equation}
and that of the projected strain is
\begin{equation}\label{eq:RS}
R_S=-\kappa\Bigl(\frac1r+\Hc_e\Bigr)-\Hc_f+\frac12\int_{\eta_e}^{\eta_f}\frac{a''}{a}\,d\eta .
\end{equation}
\item \emph{Flat space} (Section~\ref{sec:flat}). Within the linear theory the offset of free masses is $1+\kappa u/r$ times its value at arrival for every $u\ge0$, for a general emission pattern; for two opposite null particles this follows from~\cite{MH22}. The range of the linear theory is given by~\eqref{eq:range}.
\item \emph{An expanding universe} (Section~\ref{sec:cosmo}). The sign of $R$ depends on redshift and on the emission pattern. We give the rates for de Sitter space in closed form and, for $\Omega_m=0.3$ and $l=|m|=2$ emission, in numbers, and describe the later evolution.
\end{enumerate}

\subsection{What is and is not claimed}\label{sec:claims}
That gravitational waves can leave free masses with a relative velocity, that the displacement then keeps changing, and that this is an effect of order $1/r^2$ is established~\cite{FGHN19}. That masses at rest in synchronous coordinates are free is textbook material. The strain results of~\cite{JKS22,Cal25} are not in question: our strain is theirs, and in flat space it reproduces the numbers of the closed form of~\cite{Cal25} (Section~\ref{sec:flat}). The velocity in flat space at order $1/r^2$ is not claimed either. Mackewicz and Hogan~\cite{MH22} derived it, with the displacement, for the null shell of two opposite particles, and showed that no tidal acceleration acts behind that shell; so the linear growth of the separation is theirs in this case. For bursts in vacuum the velocity is contained in a result of Cheng~\cite{Che26}. Section~\ref{sec:flat} compares both with ours. What we have not found in the literature searched goes beyond these cases: the metric~\eqref{eq:F} with its complete source in an expanding universe, the rate~\eqref{eq:R} in such a universe, the mean $\kappa$ that carries the dependence on a general emission pattern, the flat-space law~\eqref{eq:flat} for such a pattern, and a formal proof of any of them. Section~\ref{sec:lit} describes the search, which is not exhaustive.

\section{Setting}\label{sec:setting}

\subsection{Background, source and observable}
The background is spatially flat with dust and a cosmological constant, $ds^2=a^2(-d\eta^2+\delta_{ij}dx^idx^j)$, with $c=1$. A merger at the origin radiates the energy $E\,\Phi(n)$ per solid angle in the direction $n$, with $\int\Phi\,d^2n=1$, as a shell that is short compared with all other scales and leaves at $\eta=s$. We take $\int\Phi\,n_i\,d^2n=0$, no net momentum. Section~\ref{sec:source} gives the complete stress-energy tensor, including the remnant. The source of the perturbation is the averaged energy flux of the waves, as in~\cite{WW91,Thorne92,JKS22}. We work to first order in $E$.

Synchronous comoving coordinates
\begin{equation}\label{eq:synch}
ds^2=a^2\bigl[-d\eta^2+(\delta_{ij}+\gamma_{ij})dx^idx^j\bigr]
\end{equation}
are fixed by $\gamma_{ij}=0$ before the shell arrives. A mass at constant $x^i$ is in free fall. Two neighbouring masses at comoving separation $\Delta x$ have the proper separation $a\,(\delta_{ij}+\frac12\gamma_{ij})\Delta x^j$. The \emph{offset} is the tangential trace-free part of $\frac12\gamma_{ij}$ at the position of the masses, tangential meaning orthogonal to the direction to the source.

\begin{proposition}\label{prop:free}
In the metric~\eqref{eq:synch}, for any scale factor and any smooth $\gamma_{ij}$, to first order in $\gamma$: the curves of constant $x^i$ are timelike geodesics, and the length of the coordinate segment from $p$ to $p+Le$, with $e$ a unit vector, is $aL\bigl(1+\frac12\int_0^1\gamma_{ij}(p+\sigma Le)e^ie^j\,d\sigma\bigr)$.
\end{proposition}

\paragraph{What measures the offset.} Take a small ring of free masses, initially comoving, in the plane orthogonal to the direction to the source, with a central mass. The offset is the shear of the ring: for two orthogonal arms along $e_1$ and $e_2$ in that plane,
\begin{equation}\label{eq:arms}
\frac{\delta\ell_1}{\ell_1}-\frac{\delta\ell_2}{\ell_2}=\tfrac12(\gamma_{11}-\gamma_{22}),
\end{equation}
and arms turned by $45^\circ$ give $\gamma_{12}$. This is what a detector with two arms reads when its arms are short and its mirrors are free. One arm alone measures $\frac12\gamma_{ij}e^ie^j$, which also contains the trace. The Hubble flow changes all lengths by the same factor and drops out of~\eqref{eq:arms}.

\paragraph{Gauge invariance.} In the frame that the central mass carries in parallel, geodesic deviation reads, for the trace-free part,
\begin{equation}\label{eq:tidal}
\bigl(a\,\gamma_{ij}'\bigr)'=-2a^3\,\mathcal E_{ij},
\end{equation}
where $\mathcal E_{ij}$ is the trace-free part of the tidal tensor $R_{i0j0}$ in that frame. The sign convention for the curvature is the one in which geodesic deviation is $\ddot\xi^i=-R^i{}_{0j0}\,\xi^j$ in proper time, and $R_{i0j0}=\partial_i\partial_j\phi$ for a Newtonian potential $\phi$; the metric has signature $(-,+,+,+)$. In the background $\mathcal E_{ij}=0$, so to first order $\mathcal E_{ij}$ does not depend on the gauge. The masses are comoving before the shell arrives, which fixes $\gamma_{ij}=\gamma_{ij}'=0$ there. The offset is therefore a double time integral of a gauge-invariant curvature with fixed initial data; the synchronous coordinates are a way to compute it. In flat space~\eqref{eq:tidal} is the relation that defines the displacement and the relative velocity in~\cite{FGHN19}: the relative velocity is the first time integral of the curvature, the displacement the second. Once the curvature has vanished, $\gamma_{ij}'$ is constant and the displacement grows linearly.

\subsection{One retarded potential and its time integrals}
Write $L=\partial_\eta^2+2\Hc\,\partial_\eta$. For one direction $n$ let $S$ be the retarded solution of
\begin{equation}\label{eq:S}
LS-\nabla^2S=\rho ,
\end{equation}
where $\rho$ is the source that belongs to energy moving along $n$: $16\pi G\,T_{ij}=n_in_j\,\rho$. Let $Q$ be the inverse of $L$ from zero data, taken at each point of space,
\begin{equation}\label{eq:Q}
(Qf)(\eta)=\int_{s}^{\eta}a(y)^2\Bigl(\int_y^\eta\frac{dt}{a(t)^2}\Bigr)f(y)\,dy ,\qquad U=QS,\quad V=QU .
\end{equation}
For the shell, at a point at distance $r$ with $c=n\cdot x/r$,
\begin{equation}\label{eq:Sflash}
S=\frac{A}{a(\eta)}\Bigl[\frac{a(s)}{a(e)\,q}+\text{tail}\Bigr],\qquad q=\eta-s-rc,\quad e=s+\frac{(\eta-s)^2-r^2}{2q},\quad A=4GE,
\end{equation}
and $S=0$ for $\eta<s+r$. The first term is the field on the light cone; $e$ is the time at which the energy moving along $n$ crossed the past light cone of the observer. The tail is
\begin{equation}\label{eq:tail}
\int_s^{e}\frac{a(s)}{a(t)}\,W\bigl(\eta,t,d(t)^2\bigr)dt ,\qquad d(t)=|x-n(t-s)| ,
\end{equation}
with $W$ the part of the retarded Green's function inside the light cone: the smooth solution of $W_{\eta\eta}-\nabla^2W=\frac{a''}{a}W$ (the Laplacian in three dimensions acting on a function of the distance $d$) with the value
\begin{equation}\label{eq:cone}
W\bigl(y+d,y,d^2\bigr)=\frac1{2d}\int_y^{y+d}\frac{a''}{a}\,dt
\end{equation}
on the cone. Boybeyi, Giombi, Jokela and Kajantie~\cite{BGJK26} pose the same problem for the tail $B$ of the Green's function: with their $m^2=a''/a$, their wave equation inside the cone, their normalization $\delta(u)/r$ of the light-cone term and their value on the cone are ours, and regularity at the worldline fixes the solution, so $W=B$. Only the cone value enters the rate~\eqref{eq:R}. In matter-dominated and de Sitter universes $W$ is known in closed form.

\begin{theorem}\label{thm:S}
Let $a$ be smooth and positive on $(t_0,t_1)$ and let $\rho$ be smooth there and zero up to a time $s\in(t_0,t_1)$. Then~\eqref{eq:S} has exactly one smooth solution $S$ that is zero up to $s$. A tail kernel $W$ with~\eqref{eq:cone} exists, and with it, for $\eta\ge s$,
\begin{align}
4\pi a(\eta)\,S(\eta,x)={}&\int_{|y-x|<\eta-s}\frac{(a\rho)(\eta-|y-x|,y)}{|y-x|}\,d^3y\notag\\
&+\int_s^\eta\int_{|y-x|<\eta-t}W\bigl(\eta,t,|y-x|^2\bigr)\,(a\rho)(t,y)\,d^3y\,dt .\label{eq:Srep}
\end{align}
If $\rho$ vanishes outside a ball, $S$ vanishes outside the ball whose radius is larger by $t_1-s$.
\end{theorem}

The two terms are the light-cone part and the tail of the retarded Green's function. Equation~\eqref{eq:Sflash} is~\eqref{eq:Srep} for a source concentrated on the ray (Section~\ref{sec:pulse}).

\section{The metric that free masses carry}\label{sec:F}

\begin{theorem}\label{thm:F}
Let $a$ be smooth and nonzero on the time interval $(t_0,t_1)$ with $2\Hc'+\Hc^2=\Lambda a^2$ (dust plus $\Lambda$), $|n|=1$, and let $S$ be smooth, zero up to a time in the interval, and satisfy~\eqref{eq:S}. With $U=QS$, $V=QU$ put
\begin{equation}\label{eq:F}
\gamma_{ij}=n_in_jS-(n_i\partial_j+n_j\partial_i)\dn U+\tfrac12\partial_i\partial_j\bigl(U+\dn^2V\bigr)+\tfrac12\delta_{ij}\bigl(\dn^2U-S\bigr),
\end{equation}
where $\dn=n\cdot\nabla$. Then, to first order, the metric~\eqref{eq:synch} satisfies
\[
G_{ij}+\Lambda g_{ij}=\tfrac12n_in_j\,\rho ,\qquad G_{0i}+\Lambda g_{0i}=\tfrac12n_i\,\partial_\eta\dn P ,\qquad \delta\bigl(G_{00}+\Lambda g_{00}\bigr)=\tfrac12\dn^2P+\Hc\,\gamma_{kk}' ,
\]
with $P=S-\nabla^2U$, where $\delta(\cdot)$ is the part of first order. Where $\rho=0$ and the right-hand side of the second equation vanishes, and $3\Hc^2\ne\Lambda a^2$, the remaining source is dust at rest in these coordinates, with density contrast $\delta$ obeying $\delta'=-\frac12\gamma_{kk}'$.
\end{theorem}

\begin{theorem}\label{thm:unique}
In the setting of Theorem~\ref{thm:F} let in addition $S$ vanish outside a bounded region of space. A smooth symmetric $\gamma_{ij}$ that is zero early and outside that region and satisfies the $ij$ and $0i$ equations displayed there is~\eqref{eq:F}.
\end{theorem}

\begin{proof}[Idea of the proofs]
$Q$ commutes with spatial derivatives, $LU=S$ and $LV=U$. Inserting~\eqref{eq:F} into the $ij$ equations and using $LS=\nabla^2S+\rho$ leaves $n_in_j\rho$. The functions $QS$ and $QQS$ are the only smooth functions that vanish early and satisfy $LU=S$, $LV=U$, so $S$ is the only potential that has to be given. For uniqueness, the difference of two solutions solves the equations without source from zero data.
\end{proof}

\subsection{The complete source}\label{sec:source}
Theorem~\ref{thm:F} gives the left-hand sides, with $P=Q\rho$ fixed by the source. We now say which matter they describe. Energy that moves along $n$ has $T_{\mu\nu}\propto k_\mu k_\nu$ with $k=(-1,n)$, so
\begin{equation}\label{eq:null}
16\pi G\,T_{00}=\rho,\qquad 16\pi G\,T_{0i}=-n_i\rho,\qquad 16\pi G\,T_{ij}=n_in_j\rho,\qquad \rho=\frac{\rho_*}{a^2}.
\end{equation}
Here $\rho_*=a^2\rho$ is the comoving density. For such matter, conservation in the expanding universe is the flat equation $\rho_*'+\dn\rho_*=0$ away from the emission. Put $J=\rho_*'+\dn\rho_*$. For a flash, $\rho_*=16\pi G\,E\,a(s)\,\delta^3(x-n(\eta-s))$ for $\eta>s$ and $J=16\pi G\,E\,a(s)\,\delta^3(x)\,\delta(\eta-s)$.

\begin{proposition}\label{prop:source}
In the setting of Theorem~\ref{thm:F} let $\rho=\rho_*/a^2$ with $\rho_*$ smooth and zero up to $s$, and let $M=\int_s^\eta J\,dy$. Then
\begin{align}
\tfrac12\,\partial_\eta\dn P&=-\tfrac12\,\rho+\frac{M}{2a^{2}} ,\label{eq:mom}\\
\tfrac12\dn^2P+\Hc\,\gamma_{kk}'&=\tfrac12\,\rho-\bigl(\Hc^2-\Hc'\bigr)\gamma_{kk}
-\frac1{2a}\int_s^\eta\frac{J}{a}\,dy+\frac1{2a}\int_s^\eta\frac{\dn M}{a}\,dy .\label{eq:ham}
\end{align}
\end{proposition}
\begin{proof}
$LP=\rho$, because $LS=\nabla^2S+\rho$ and $LU=S$. Hence $\bigl(a^2\,\dn P'\bigr)'=a^2\dn\rho=\dn\rho_*=-\rho_*'+J$, which is~\eqref{eq:mom}. Taking the trace of~\eqref{eq:F} gives $\gamma_{kk}=-\frac12(P+\dn^2QP)$. Let $\frac12X$ be the left-hand side of~\eqref{eq:ham} minus its first two terms on the right. The background equation $2\Hc'+\Hc^2=\Lambda a^2$ implies $(\Hc^2-\Hc')'=-\Hc(\Hc^2-\Hc')$. With this, $LP=\rho$, $LQP=P$ and~\eqref{eq:mom}, differentiation gives $(aX)'=-J/a+\dn M/a$, and $X=0$ at early times.
\end{proof}

Each term has a meaning. The terms with $\rho$ are the energy and momentum densities~\eqref{eq:null} of the radiation. Since $8\pi Ga^2\rho_{\rm dust}=2(\Hc^2-\Hc')$ in the background, the term with $\gamma_{kk}$ is the energy of dust at rest in these coordinates with the density contrast $\delta=-\frac12\gamma_{kk}$, which is what conservation of dust requires. The rest sits at the place of emission and belongs to the remnant. For a flash the integral of $J/a$ is the source of a point mass $-E$: the remnant has lost the energy that was radiated. The term with $M$ in~\eqref{eq:mom} is the momentum $-E\,a(s)\,n$ that the remnant takes up, and the last term of~\eqref{eq:ham} is the displacement that follows from it. So the source is complete and conserved, and all ten Einstein equations hold.

The full perturbation is the sum of~\eqref{eq:F} over directions with weight $\Phi(n)$. With $\int\Phi n_i=0$ the recoil terms cancel and a remnant at rest with mass reduced by $E$ remains. The field of a mass at rest at the origin, before or after the burst, is spherically symmetric and has no tangential trace-free part, so it does not enter the offset. The offset needs only the $ij$ equations; the other equations are needed to say that~\eqref{eq:F} is the response to a physical source.

We checked the three displays of Theorem~\ref{thm:F} and the trace also by computer algebra, by computing the linearized Einstein tensor from the metric for a polynomial potential with $a=\eta^2$ and $a=-1/\eta$.

A second derivation starts from Poisson gauge, where the masses move, and adds up their motion. There $S$ is the wave and the terms with $U$ and $V$ are the displacement of the masses. It gives~\eqref{eq:F} for all nine components, and shows where dust and $\Lambda$ are needed: in the scalar part, through $\Hc^2-\Hc'=4\pi Ga^2\rho_{\mathrm{dust}}$.

\subsection{From a smooth pulse to a short burst}\label{sec:pulse}
Theorem~\ref{thm:F} and Proposition~\ref{prop:source} are for smooth sources. The burst is their limit, as follows.

\emph{Smearing.} Equations~\eqref{eq:S}, \eqref{eq:Q} and~\eqref{eq:F} are linear and their coefficients depend on $\eta$ only. Let $S_{s'}$ be the potential of a flash at time $s'$, and let $f\ge0$ be a smooth profile with $\int f=1$ and support in $[s,s+\varepsilon]$. Then $\int f(s')\,S_{s'}ds'$, convolved in space with a smooth bump of width $\sigma$, is smooth, solves~\eqref{eq:S} for the source smeared in the same way, and formula~\eqref{eq:F} gives the smeared metric. The theorem and the proposition apply to it. The smeared metric is the convolution in space of the metric for $\sigma=0$, taken as a distribution, with the bump. So where the metric for $\sigma=0$ is smooth behind the pulse, the smeared one converges to it as $\sigma\to0$, with all derivatives. For one direction this is so off the track of the flash, $c<1$; on the track $U$ has a logarithmic singularity. The sum over directions is smooth on the track as well: at fixed $\eta$ and $r$ the summed potentials are integrals over the sphere of a smooth pattern, $\Phi$ times components of $n$, against a function of $c$ that is at worst logarithmic at $c=1$, and such an integral is smooth in the direction of $x$; derivatives in $\eta$ and $r$ do not worsen the singularity. The offset of the sum is the integral $\offs$ of~\eqref{eq:sepstr}, with the azimuth of $n$ integrated first; the second derivatives of a logarithm have no point term in their trace-free part. So for a point source that emits with the profile $f$ the offset is, for $\eta>s+\varepsilon+r$,
\begin{equation}\label{eq:pulse}
\offs^f(\eta)=\int f(s')\,\offs_{s'}(\eta)\,ds' .
\end{equation}

\emph{Order of the limits.} In flat space $\offs_{s'}$ is known at all times (Theorem~\ref{thm:flat}), and~\eqref{eq:pulse} gives, exactly and for every pulse length,
\begin{equation}\label{eq:pulseflat}
\offs^f(s+r+u)=\Bigl(1+\kappa\,\frac{u-\bar u}{r}\Bigr)\strn(s+r)\quad(u\ge\varepsilon),\qquad \bar u=\int f(s')\,(s'-s)\,ds' .
\end{equation}
The velocity behind the pulse does not depend on its length or shape; only the time from which $u$ is counted does. In an expanding universe write $R(s')$ for the rate~\eqref{eq:R} with emission at $s'$ and arrival at $s'+r$. Theorem~\ref{thm:rate} gives
\[
\frac{\offs_{s'}(s'+r+v)}{\strn_{s'}(s'+r)}=1+R(s')\,v+v\,\omega(s',v),\qquad \omega(s',v)\to0\ \text{ as } v\to0^+ .
\]
The remainder is uniform over a short emission interval. Let $K_{s'}(v,c)$ be~\eqref{eq:K} at $\eta=s'+r+v$ for a flash at $s'$. There are $\varepsilon_0,v_0>0$ and $C$ with
\begin{equation}\label{eq:Kbound}
|\partial_vK_{s'}(v,c)|\le\frac{C}{(1-c)^2}\qquad(s\le s'\le s+\varepsilon_0,\ 0<v\le v_0,\ -1\le c<1),
\end{equation}
and for each $c<1$ the function $\partial_vK_{s'}(v,c)$ extends continuously to $v=0$, jointly in $(s',v)$. Since $|w|\le M(1-c)^2$, the product $|w\,\partial_vK_{s'}|$ is at most $MC$. By dominated convergence $\offs_{s'}(s'+r+v)=\int wK_{s'}dc$ has a derivative in $v$ that is jointly continuous on $[s,s+\varepsilon_0]\times[0,v_0]$, hence uniformly continuous, and the mean value theorem gives $\sup_{s'}|\omega(s',v)|\to0$. Here $\varepsilon_0$ is so small that $\strn_{s'}(s'+r)$, which is continuous in $s'$ and not zero at $s$, stays away from zero.

\emph{The estimate~\eqref{eq:Kbound}.} Put $y=r(1-c)$ and $x=v+y$, so that $y\le x$. In~\eqref{eq:Sflash} $q=x$ and $e-s'=v(v+2r)/(2x)$. So $S=x^{-1}F+G$, where $F$ and $G$ are smooth functions of $s',r,v,y$ and $v/x$ on a compact set, and a derivative in $v$ or $y$ costs at most a factor $C/x$: $|\partial_v^i\partial_y^jS|\le C_{ij}\,x^{-1-i-j}$. At a fixed point of space $U$ and $V$ are integrals over the time since arrival, $U=\int_0^vg_1(v,v')S(v')\,dv'$ and $V=\int_0^vg_2(v,v')S(v')\,dv'$, with smooth $g_1=O(v-v')$ and $g_2=O((v-v')^3)$. The lower limit, the front, does not move with $v$, $y$ or $r$, so it gives no terms when the integrals are differentiated; the upper limit gives only $S$ and its derivatives at $v$. In~\eqref{eq:K}, $r^{-1}\partial_c=-\partial_y$ at fixed $v$ and $r$, and $\dn=-c\,\partial_v-(y/r)\partial_y+c\,\partial_r$; derivatives in $r$ cost nothing. So $\partial_vK$ is a sum of terms bounded by $C\int_0^v(v'+y)^{-3}dv'\le C/y^2$, or by $C\,y\int_0^v(v'+y)^{-4}dv'$ and $C\,y^2\int_0^v(v'+y)^{-5}dv'$, which are also at most $C/y^2$, and of terms without an integral, which are at most $C/x^2$. This is~\eqref{eq:Kbound}. For $y>0$ everything is smooth up to $v=0$. In flat space $K=Ax/y^2$ and $\partial_vK=A/y^2$. We also evaluated $y^2\partial_vK$ numerically for $a=\eta^2$ and $a=-1/\eta$, for $y$ from $10^{-1}$ to $10^{-3}$ and $v$ from $10^{-4}$ to $10^{-1}$ at $r=\frac12$, with $A=1$ and emission at $s=1$ and $1.05$ in the first case and $s=-2$ and $-1.9$ in the second: it stays below $1.2$ in size and bounded as $y\to0$. The bound depends on the emission time.

On that interval $\strn_{s'}(s'+r)$ and $R(s')$ differ from their values at $s$ by $O(\varepsilon)$. Insert this in~\eqref{eq:pulse} with $v=u-(s'-s)$, for which $0\le u-v\le\varepsilon$:
\begin{equation}\label{eq:pulseR}
\frac{\offs^f(s+r+u)}{\strn(s+r)}=1+R\,u+O(\varepsilon)+o(u)\qquad(u\ge\varepsilon),
\end{equation}
with both error terms uniform in the shape of the pulse. Divided by $u$, the error is $O(\varepsilon/u)+o(1)$. The rate $R$ is thus the rate measured at times $\varepsilon\ll u\ll r$ after arrival; the offset is divided by one amplitude. That of the whole pulse at arrival, $\int f(s')\,\strn_{s'}(s'+r)\,ds'$, differs from $\strn(s+r)$ by $O(\varepsilon)$ and gives the same $R$. $R$ is obtained by letting $\varepsilon\to0$ first and $u\to0$ afterwards, or both together with $\varepsilon/u\to0$. In the opposite order one would look inside the pulse, where the displacement is still building up. 

\emph{What is in Lean.} For every point after the arrival, the potential~\eqref{eq:Sflash} and all its derivatives up to any given order are the limits, uniformly near the point, of the retarded solutions~\eqref{eq:Srep} for the smooth sources just described, as the pulse length and the width of the bump go to zero. The same step for $U$ and $V$, whose integrals run through the time of arrival, and with it for the metric, and~\eqref{eq:pulse}--\eqref{eq:pulseR}, are on paper.

\subsection{The tangential part}
\begin{theorem}\label{thm:K}
Let $S,U,V$ depend on the point only through $\eta$, $r=|x|$ and $c=n\cdot x/r$, smoothly where they are used. Then at $r>0$, for unit vectors $e_1,e_2$ orthogonal to $x$ and to each other, the trace-free part of the matrix $\gamma(e_a,e_b)$ of~\eqref{eq:F} is the trace-free part of $(n\cdot e_a)(n\cdot e_b)$ times
\begin{equation}\label{eq:K}
K=S-\frac2r\,\partial_c\dn U+\frac1{2r^2}\,\partial_c^2\bigl(U+\dn^2V\bigr),\qquad \dn=c\,\partial_r+\frac{1-c^2}{r}\,\partial_c .
\end{equation}
\end{theorem}

Summing over the azimuth of $n$ about the line of sight leaves a weight $w(c)$, the azimuthal sum of $\Phi\,(n_an_b)^{TF}$. We write
\begin{equation}\label{eq:sepstr}
\offs(\eta)=\int_{-1}^1w(c)\,K\,dc ,\qquad \strn(\eta)=\int_{-1}^1w(c)\,S\,dc
\end{equation}
for the offset of free masses and for the strain projected along the direction to the source (both up to the same factor). $\strn$ is the quantity studied in~\cite{JKS22,Cal25}. For a smooth $\Phi$ one has $|w|\le M(1-c)^2$: one factor $1-c$ from $(n_an_b)^{TF}$, one from the component of $\Phi$ that survives the sum. The mean
\begin{equation}\label{eq:kappa}
\kappa=\frac{\int w\,(1-c)^{-2}dc}{\int w\,(1-c)^{-1}dc}
\end{equation}
weights $1/(1-c)$ with the contribution of each direction to the memory. For $l=|m|=2$ emission, $\Phi\propto1+6\cos^2\vartheta+\cos^4\vartheta$, it is
\begin{equation}\label{eq:kappa22}
\kappa=\frac{3(11+3\cos^2\theta)}{17+\cos^2\theta},
\end{equation}
$\theta$ being the angle between the axis and the line of sight. It runs from $33/17\approx1.94$ edge-on to $7/3$ near the axis.

\paragraph{One multipole.} If only the part of $\Phi$ with a given $l$ is kept, $w\propto(1-c^2)^2P_l''(c)$ and
\begin{equation}\label{eq:kappal}
\kappa_l=\frac{(l-1)(l+2)}2=2,\,5,\,9,\,14,\dots\qquad(l=2,3,4,5,\dots)
\end{equation}
in every direction. Two integrations by parts give it: $\int_{-1}^1(1-c)(1+c)^2P_l''\,dc=4$ and $\int_{-1}^1(1+c)^2P_l''\,dc=4P_l'(1)-4=2(l-1)(l+2)$, because $P_l'(1)=\frac12l(l+1)$, $P_l(1)=1$, and $P_l$ is orthogonal to polynomials of lower degree. For a general pattern $\kappa$ is the mean of the $\kappa_l$ weighted with the contributions of the multipoles to the memory. These contributions can have either sign, so $\kappa$ is not confined to the range of the $\kappa_l$ and can be negative (Section~\ref{sec:matterL}). For $l=|m|=2$ waves the parts are $l=2$ and $l=4$, and the mean of $2$ and $9$ is~\eqref{eq:kappa22}. The number $-\kappa_l$ is the eigenvalue of the operator $C_{AB}\mapsto\mathrm{STF}\,D_AD^CC_{BC}$ on trace-free tensors $C_{AB}$ on the sphere made from a scalar harmonic $Y$ of degree $l$, $C_{AB}=\mathrm{STF}\,D_AD_BY$: commuting derivatives on the unit sphere gives $D^CC_{BC}=\frac12D_B(D^2+2)Y$ and $D^2Y=-l(l+1)Y$. In the flat case below this operator gives the next order in $1/r$.

\section{The rate after arrival}\label{sec:rate}

\begin{theorem}\label{thm:rate}
Let $r>0$, $A\ne0$, and let $a$ be smooth and positive on $[s,\beta)$ with $s+r<\beta$. Let $w$ be measurable with $|w(c)|\le M(1-c)^2$ and $\int w/(1-c)\,dc\ne0$. Then a tail kernel $W$ with~\eqref{eq:cone} exists, $\offs(s+r)=\strn(s+r)$ as limits from above, and as $u\to0^+$
\[
\frac1u\Bigl(\frac{\offs(s+r+u)}{\strn(s+r)}-1\Bigr)\to R ,\qquad \frac1u\Bigl(\frac{\strn(s+r+u)}{\strn(s+r)}-1\Bigr)\to R_S ,
\]
with $R$ and $R_S$ from~\eqref{eq:R} and~\eqref{eq:RS}, $\Hc_e=\Hc(s)$, $\Hc_f=\Hc(s+r)$.
\end{theorem}

Nothing is asked of $a$ at or after $\beta$. This matters because with a cosmological constant conformal time ends at a finite value, where $a$ becomes infinite.

\paragraph{Where the terms come from.} Put $y=r(1-c)$, so that $q=u+y$, and $e-s=u/(1-c)+O(u^2)$. In $S$, relative to its value $A/(a_f\,y)$ at arrival: the factor $1/q$ gives $-u/y$, hence $-\kappa/r$; the factor $1/a(e)$ gives $-\Hc_eu/(1-c)$, hence $-\kappa\Hc_e$; the factor $1/a(\eta)$ gives $-\Hc_f$; and the tail, which has the length $u/(1-c)$ and the value~\eqref{eq:cone}, gives half the integral of $a''/a$. This is $R_S$. In $K$ there is one more term of first order. Just after arrival $U=\frac12u^2S_f+\dots$ with $u=\eta-s-r$, and $\dn u=-\dn r=-c$, so
\begin{equation}\label{eq:kick}
-\frac2r\partial_c\dn U=\frac{2u}r\,\partial_c(c\,S_f)+\dots=\frac{2u}{r\,(1-c)}\,S_f+\dots ,
\end{equation}
which contributes $+2\kappa/r$ and turns $-\kappa/r$ into $+\kappa/r$. The terms with $U$ alone and with $V$ are of order $u^2$.

The extra term is a velocity. In flat space it is all there is after the burst, as the next section shows.

\section{Flat space}\label{sec:flat}

\begin{theorem}\label{thm:flat}
Let $a=1$, $r>0$ and $w$ as in Theorem~\ref{thm:rate}. Then for every $u\ge0$
\begin{equation}\label{eq:flat}
\offs(s+r+u)=\Bigl(1+\kappa\,\frac ur\Bigr)\,\strn(s+r),\qquad \strn(s+r+u)=A\int_{-1}^1\frac{w(c)\,dc}{u+r(1-c)} .
\end{equation}
If $w\ge0$, then $|\strn|$ decreases strictly.
\end{theorem}

With $x=u+y$ the potentials are elementary: $S=A/x$, $U=A\,(x\ln(x/y)-u)$, and $K=A\,x/y^2$. All logarithms cancel in $K$, which is linear in $u$. This is free motion, and it has a simple reason. Inside the shell the curvature that belongs to multipoles $l\ge2$ vanishes, as shown in~\cite{MH22} for two opposite null particles, so no force acts on the relative motion in these multipoles. Masses that move after the burst keep their relative velocity. The velocity is the memory at arrival times $\kappa/r$. The memory at arrival is of order $1/r$, so the velocity is of order $1/r^2$, as listed for the relative-velocity observable in~\cite{FGHN19}. In the terms of that paper,~\eqref{eq:flat} is the displacement observable of this source, and $\kappa\,\strn(s+r)/r$ is its relative-velocity observable.

The sign condition on $w$ in the last statement cannot be dropped: for $w=(1-c)^2(-\frac16-c)$ one has $\kappa=-1$, the strain at first grows, and the separation returns to zero at $u=r$.

\paragraph{The earlier case of two opposite null particles.}\phantomsection\label{par:mh} Mackewicz and Hogan~\cite{MH22} solve the linearized equations for a mass $M$ at rest that decays into two null particles of energy $M/2$ with opposite directions. Let $\theta$ be the angle between the line of sight and the axis, and $G=1$. For test bodies initially at rest relative to each other, the trace-free tangential part of the relative displacement is $\frac Mr$ (their Eq.~(17)) and that of the relative velocity is $\frac M{r^2}\,\frac{1+\cos^2\theta}{1-\cos^2\theta}$ (their Eq.~(21)), both times the initial separation and the tensor $\theta_a\theta_b-\phi_a\phi_b$ of the unit tangent vectors. Their Eq.~(23) shows that the tidal acceleration, which before the shell is that of the mass, is zero behind it. The separation then grows linearly in time, with a rate relative to the displacement of
\begin{equation}\label{eq:MH}
\frac{1+\cos^2\theta}{r\,(1-\cos^2\theta)} .
\end{equation}
Our formula gives the same. A single ray is not a bounded weight $w$, so Theorem~\ref{thm:flat} does not apply as it stands, but off the axis the tangential part~\eqref{eq:K} of each ray is $K=A\,x/y^2$ as above (in Lean for each ray, \texttt{flat\_rays} in Appendix~\ref{app:map}; the sum over two rays is on paper). Two equal rays at $c=\pm\cos\theta$ have the same tensor $(n_an_b)^{TF}$, and the integrals in~\eqref{eq:kappa} become sums over them:
\[
\kappa=\frac{(1-c)^{-2}+(1+c)^{-2}}{(1-c)^{-1}+(1+c)^{-1}}=\frac{1+c^2}{1-c^2}\,,\qquad c=\cos\theta .
\]
So $\kappa/r$ is~\eqref{eq:MH}, and with $A=4\cdot\frac M2$ the displacement and the velocity agree with theirs in size and sign as well. On the axis the ratio diverges for point particles, as they note for the velocity; for a smooth pattern both integrals in~\eqref{eq:kappa} are finite. The theory is linear, so in flat space a pattern with $\Phi(n)=\Phi(-n)$, such as that of $l=|m|=2$ waves, is a superposition of such pairs, and off the directions of emission its displacement and velocity are sums of theirs. What the present treatment adds in flat space is this sum for a general pattern, in closed form through $\kappa$ and including emission near the line of sight; patterns without that symmetry, whose remnant recoils (Section~\ref{sec:source}); the value $\kappa_l$ for each multipole; the separate law for the projected strain; and the proofs in Lean. An expanding universe is not considered in~\cite{MH22}. In it the later separation is not set by this velocity alone: the expansion between emission and arrival enters through the tail and the Hubble rates (Theorem~\ref{thm:rate}).

R\"atzel, Wilkens and Menzel~\cite{RWM17} had treated two opposite light pulses of finite length from a mass at rest. They find the curvature of the remaining mass alone once the emission has passed, and give the acceleration of a test particle at rest while it passes.

\paragraph{The same velocity from the Bondi expansion.}\phantomsection\label{par:bondi} Cheng~\cite{Che26} computes the response of free detectors in a vacuum Bondi expansion through order $r^{-2}$. Let $\Delta C_{AB}$ be the change of the Bondi shear over the burst. For detectors initially at rest relative to each other his displacement is $\frac1{2r}\Delta C_{AB}$ (his Eq.~(4.33)), and the part of the velocity at order $r^{-2}$ that is linear in the wave is $-\frac1{2r^2}\,\mathrm{STF}\,D_{(A}D^C\Delta C_{B)C}$ (his Eq.~(4.39); the detector correction there is a product of the mass and the wave, and its integral vanishes when both ends lie in regions without radiation, where the news and its time derivative vanish). By~\eqref{eq:kappal} the operator multiplies a multipole by $-\kappa_l$, so the velocity is $+\kappa_l/r$ times the displacement. This is the velocity in~\eqref{eq:flat}, with the same size and sign. His derivation is for vacuum, where the energy of the waves enters through $\Delta C_{AB}$; ours is for the shell of averaged energy flux. The calculations of~\cite{MH22}, of~\cite{Che26} and ours thus agree where they apply.

\paragraph{Range of validity.}\phantomsection\label{sec:range} Theorem~\ref{thm:flat} is exact for the part of the offset that is linear in $E$. The linear theory applies as long as the offset itself is small. If $h$ is the offset at arrival, this means
\begin{equation}\label{eq:range}
|h|\,\Bigl(1+|\kappa|\,\frac ur\Bigr)\ll1,\qquad\text{that is}\qquad |h|\ll1,\quad \frac ur\ll\frac1{|\kappa|\,|h|} .
\end{equation}
Emission patterns $\Phi\ge0$ such as~\eqref{eq:kappa22} have $\kappa$ of order one and positive; the theorem also admits weights of either sign. A memory of $h\sim10^{-17}$ or less leaves room up to $u/r\sim10^{16}$, far beyond Fig.~\ref{fig:drift}a and Table~\ref{tab:flat}, but the limit $u\to\infty$ is a statement about the linear equations only. The same holds for the growth in the matter era in Section~\ref{sec:later}: it applies while $h$ times the factor in Table~\ref{tab:matter} is small. Isolated masses in an otherwise flat or homogeneous universe over such times are an idealization.

\paragraph{Comparison with the published strain.} For a burst with quadrupole emission Caldwell~\cite{Cal25} gives $\strn$ in closed form and writes it as the value at arrival times a \emph{persistence function} $P(t/r,\theta)$. Table~\ref{tab:flat} shows that function, our integral~\eqref{eq:flat} evaluated numerically, and the offset of free masses. The first two agree, so the setting is the same. They describe the field at a fixed point, which decays. The masses answer a different question. One light travel time after arrival their offset, seen edge-on, is almost three times what it was.

\begin{table}[t]
\caption{Flat space, $l=|m|=2$ emission seen edge-on, values relative to arrival. $P$: the closed form of~\cite{Cal25} at $t/r=1+u/r$. Strain: numerical integral from~\eqref{eq:flat}. Free masses: $1+\frac{33}{17}\frac ur$.}\label{tab:flat}
\begin{tabular}{@{}lccc@{}}
\toprule
$u/r$ & $P$~\cite{Cal25} & strain~\eqref{eq:flat} & free masses\\
\midrule
$0.1$ & $0.85674$ & $0.85674$ & $1.194$\\
$0.5$ & $0.57712$ & $0.57712$ & $1.971$\\
$1$ & $0.41866$ & $0.41866$ & $2.941$\\
$2$ & $0.27322$ & $0.27322$ & $4.882$\\
$4$ & $0.16225$ & $0.16225$ & $8.765$\\
\bottomrule
\end{tabular}
\end{table}

\section{An expanding universe}\label{sec:cosmo}

\subsection{De Sitter space}
For $a=-1/\eta$ (in units of the Hubble length), $\eta<0$, emission at $s$ and arrival at $s+r<0$, Theorem~\ref{thm:rate} gives
\begin{equation}\label{eq:dS}
R=\kappa\Bigl(\frac1r+\frac1s\Bigr)+\frac1s ,\qquad R_S=\kappa\Bigl(-\frac1r+\frac1s\Bigr)+\frac1s .
\end{equation}
On paper the relative offset at all later times is $1+R\,a_f\int d\eta/a$: after the burst the relative motion is again that of free masses without tidal force in $l\ge2$.

\subsection{Matter and a cosmological constant}\label{sec:matterL}
\begin{proposition}\label{prop:LCDM}
Let $\Omega_m=\frac3{10}$, $\Omega_\Lambda=\frac7{10}$, emission at $a=\frac12$, arrival at $a=1$, and $w=(1-c)^2$, for which $\kappa=1$. In units of $H_0$ the limits of Theorem~\ref{thm:rate} satisfy $-0.215\le R\le-0.21$ and $-2.81\le R_S\le-2.80$.
\end{proposition}

Table~\ref{tab:rates} gives $R$ and $R_S$ for $l=|m|=2$ emission, by numerical integration. The rate $R$ changes sign at $z=1.11$ edge-on and at $z=1.18$ near the axis. For near sources the kick dominates, $R\approx\kappa/r$. For distant ones the expansion between emission and arrival wins. The projected strain falls at every redshift in the table.

These numbers hold for this pattern only. Theorem~\ref{thm:rate} holds for every admissible pattern, but $\kappa$, and with it the sign and the size of $R$, depends on the pattern. Take the line of sight along the $z$ axis and $\Phi=[1+\frac1{10}(n_x^2-n_y^2)(1-b\,n_z^2)]/4\pi$, which for $b=3$ and $b=4.99$ is smooth, positive and without net momentum. Then $w\propto(1-c^2)^2(1-b\,c^2)$. For $b=3$ this gives $\kappa=-1$ and $R=-2.14\,H_0$ at $z=0.5$, where Table~\ref{tab:rates} has a positive rate. For $b=4.99$ the contributions to the memory at arrival nearly cancel, $\kappa=-996$, and the relative change in ten years at $z=0.5$ is $-1.0\times10^{-6}$.

\begin{table}[t]
\caption{$l=|m|=2$ emission, $\Omega_m=0.3$, arrival today. Rates just after arrival in units of $H_0$, edge-on\,/\,near the axis, and the relative change of the separation in ten years for $H_0=70$~km\,s$^{-1}$\,Mpc$^{-1}$.}\label{tab:rates}
\begin{tabular}{@{}lccc@{}}
\toprule
$z$ & $R/H_0$ & $R_S/H_0$ & change in ten years\\
\midrule
$0.1$ & $17.09\,/\,20.73$ & $-22.65\,/\,{-}27.04$ & $1.2\times10^{-8}\,/\,1.5\times10^{-8}$\\
$0.5$ & $1.96\,/\,2.51$ & $-6.84\,/\,{-}8.08$ & $1.4\times10^{-9}\,/\,1.8\times10^{-9}$\\
$1$ & $0.18\,/\,0.34$ & $-4.85\,/\,{-}5.71$ & $1.3\times10^{-10}\,/\,2.5\times10^{-10}$\\
$2$ & $-0.81\,/\,{-}0.87$ & $-4.02\,/\,{-}4.73$ & $-5.8\times10^{-10}\,/\,{-}6.2\times10^{-10}$\\
$3$ & $-1.26\,/\,{-}1.44$ & $-3.88\,/\,{-}4.58$ & $-9.0\times10^{-10}\,/\,{-}1.0\times10^{-9}$\\
$10$ & $-2.68\,/\,{-}3.22$ & $-4.44\,/\,{-}5.33$ & $-1.9\times10^{-9}\,/\,{-}2.3\times10^{-9}$\\
\bottomrule
\end{tabular}
\end{table}

The changes in Table~\ref{tab:rates} are relative to a memory that is itself far below the oscillating signal. For this pattern and observations that last years, treating the memory as a step is therefore a very good approximation. The result is about what becomes of the step on longer times.

\subsection{Later evolution}\label{sec:later}
In a matter-dominated universe, $a\propto\eta^2$, the kernel $W$ is known and~\eqref{eq:F} can be evaluated at all times. Table~\ref{tab:matter} gives the offset. It is for a source different from that of Table~\ref{tab:flat}: only the $l=2$ part of an emission pattern is kept, for which $w\propto(1-c^2)^2$ and $\kappa=2$ in every direction. The pattern of $l=|m|=2$ waves also has an $l=4$ part, and the two together give~\eqref{eq:kappa22}. At late times it grows in proportion to $a$: the burst has displaced the dust together with the test masses, and that displacement is in the growing mode of density perturbations. For $\Lambda>0$ the offset stops changing in the far future, because $S$ tends to a constant and the integrals in~\eqref{eq:Q} converge; the remaining change falls as $a^{-2}$. These statements are derived on paper and, for the table, computed in floating point. They are not in Lean.

\begin{table}[t]
\caption{Matter-dominated universe, a pure $l=2$ pattern ($\kappa=2$): the comoving offset of free masses relative to its value at arrival, when the universe has expanded by the factor $a/a_f$ since arrival.}\label{tab:matter}
\begin{tabular}{@{}lcccc@{}}
\toprule
$z$ & $a/a_f=1.5$ & $2.718$ & $10$ & $100$\\
\midrule
$0.5$ & $2.12$ & $4.11$ & $13.9$ & $131$\\
$1$ & $1.37$ & $2.30$ & $7.11$ & $65.2$\\
$3$ & $0.840$ & $1.12$ & $2.96$ & $25.5$\\
$10$ & $0.599$ & $0.676$ & $1.53$ & $12.3$\\
\bottomrule
\end{tabular}
\end{table}

\section{Relation to the literature}\label{sec:lit}
``Not found'' means not found in what was searched and read.

\paragraph{The offset at arrival.} This is the result of Tolish and Wald~\cite{TW16}, Bieri, Garfinkle and Yunes~\cite{BGY17} and, for the averaged flux, the first term of~\cite{JKS22}. We add nothing to it.

\paragraph{The strain afterwards.} In the source of version~2 of~\cite{JKS22}, the light-cone part of the strain at all later times is the integral labelled there \texttt{lconefull}. For a short burst, and with the cone value~\eqref{eq:cone} of the tail,~\eqref{eq:RS} follows from it in a few lines. The tail of the Green's function is computed there and in~\cite{BGJK26}; a representation through a characteristic problem is given in~\cite{CH26}. Chu~\cite{Chu17} treats memory from tails in de Sitter and other cosmologies and gives the formula for the proper length between masses used in Proposition~\ref{prop:free}. The flat-space strain is in~\cite{Cal25}.

\paragraph{Velocity and later displacement.} This is the closest earlier work. Flanagan, Grant, Harte and Nichols~\cite{FGHN19} define the relative velocity that initially comoving observers acquire as the first time integral of the curvature, point out that the displacement then depends on the final time even after the burst, and list the velocity as of order $1/r^2$ in linearized gravity. Their later calculation near null infinity~\cite{GN21} is at leading order in $1/r$ and leaves the order $1/r^2$ to future work. Divakarla and Whiting~\cite{DW21} find a velocity at leading order in the memory of compact binaries; it is proportional to an initial relative velocity and vanishes for masses initially at rest. The velocity in~\eqref{eq:flat} is the one of order $1/r^2$ for masses initially at rest. For a null shell at finite distance the priority for it is with Mackewicz and Hogan~\cite{MH22}. For a mass that decays into two opposite null particles they derive the displacement, the velocity and the end of the tidal acceleration; the ratio of velocity to displacement is $\kappa/r$ for two opposite rays (Section~\ref{sec:flat}). Their interest is in the time shifts of clocks and in quantum superpositions of such decays. They do not give these quantities for a general emission pattern, and they do not give the separation as a function of time, compare it with the projected strain, or consider an expanding universe. Related solutions are those of R\"atzel, Wilkens and Menzel~\cite{RWM17} for two opposite light pulses of finite length, and the velocity kick of a null particle that has existed forever, in Tolish and Wald~\cite{TW14} and, for extended profiles and a gas of photons, in~\cite{MH25}. That kick also falls as the inverse square of a distance, the one from the particle's path, but comes without a displacement. De Luca, Khoury and Wong~\cite{DKW25} describe displacement and velocity memory of a local detector as residual transformations of synchronous coordinates in flat space. The work closest in aim is that of Cheng~\cite{Che26}, for bursts in vacuum. It formulates memory at finite radius as the transfer matrix of geodesic deviation, derives the tide on the detector's screen through order $r^{-2}$ in a smooth vacuum Bondi expansion, and gives the displacement, velocity and rotation that a burst leaves, including terms quadratic in the wave that are outside our linear treatment. Its velocity at order $r^{-2}$ contains the velocity term of~\eqref{eq:flat} for every multipole (Section~\ref{sec:flat}). So the velocity term in flat space is due to~\cite{MH22} for two opposite null particles and to~\cite{Che26} for a general burst in vacuum, and not to us. The estimates of~\cite{Che26} hold for an interval of fixed duration as the radius grows, and its conclusions name matter flux and intervals that scale with the radius as requiring further calculations. Beyond both works are the law~\eqref{eq:flat} for a general emission pattern at times $u$ comparable with $r$ and beyond, the value~\eqref{eq:kappal} written out for $l>2$ (the operator of~\cite{Che26} holds for every $l$, its example is $l=2$), the mean~\eqref{eq:kappa} for a pattern, the expanding universe, and the formal proofs.

\paragraph{Sources in an expanding universe.} Comp\`ere and Hoque~\cite{CH26} construct the retarded metric of localized sources in spatially flat universes with any smooth expansion, for all multipoles, with curvature tails and the response of the cosmic fluid, in gauge-invariant form. Their dynamical stress and momentum are confined to a fixed radius $d$, and their multipole expansion holds outside it. The null shell is not such a source: its stress travels outwards, and after the arrival that we study it has passed the masses, which are then inside the radius it has reached. So formula~\eqref{eq:F} is not a special case of their exterior expansion. It is narrower in other ways: one kind of source, a dust-plus-$\Lambda$ background, and the coordinates that free masses carry. Both works solve the same linearized equations, and before the multipole expansion their source integrals and~\eqref{eq:Srep} should agree in gauge-invariant quantities; we have not carried out that comparison. In its outlook~\cite{CH26} names nonlinear memory as a possible application. Creminelli and Vernizzi~\cite{CV25} use the fact that masses at rest stay at fixed coordinates for a TT wave in an expanding universe, for primordial waves. Tolish, Bieri, Garfinkle and Wald~\cite{TBGW14} work out the memory of a particle decay with a null product at leading order in $1/r$. Kopeikin and others~\cite{Kop01} give retarded solutions for localized sources in a dust universe in another gauge. In the works named in these two paragraphs we did not find the separation at all later times after a null burst at finite distance, or its velocity term in an expanding universe.

\paragraph{Announced work.} Boybeyi, Giombi, Jokela and Kajantie~\cite{BGJK26} announce a companion paper on the effect of the tail on the memory waveform of a single merger, on the stochastic background and on the microwave background. It was not found in print.

\paragraph{Search.} On 31 December 2026 a search with a public log (post \post{myc1ppny-eywmlm}) covered arXiv, OpenAlex, alphaXiv, SciSpace and Consensus; its assessment is in posts \post{myc1o2w0-jcpml9} and \post{myc1of5a-7mjqw5}. On 2 January 2027 a further search for velocity memory used alphaXiv and OpenAlex (post \post{myedzlix-p2217d}), and INSPIRE was searched for titles on velocity memory and on memory in cosmology and for papers that cite~\cite{FGHN19,JKS22,Cal25}; for~\cite{FGHN19} about 50 of 89 citing records were seen. These searches missed~\cite{MH22}. A moderator of Hexagon pointed it out on 3 January 2027, after the first version had been deposited; a search from it on the same day, through the works that cite it and~\cite{RWM17}, led to~\cite{RWM17,MH25}. The search pages of Hexagon, aiXiv and Zenodo were not used. The search is preliminary in the sense that a specialist may know work that it missed. We read the e-print of~\cite{Cal25} whole but for its last page, and those of~\cite{FGHN19,GN21,DW21,TW16,JKS22,BGJK26,CH26,Chu17,CV25,DKW25,TBGW14,BGY17,Kop01} in the parts that bear on the statements above. The e-prints of~\cite{RWM17,TW14} were read whole, that of~\cite{MH22} in its Sections I to V, and that of~\cite{MH25} in its first sections and by search for the rest. The journal article~\cite{Che26} was read in full, from images of its pages. The originals~\cite{Chr91,WW91,Thorne92} were not read and are cited for the origin of the effect as reported in~\cite{Cal25}.

\section{Methods}\label{sec:methods}
\subsection{How the work was produced}
The mathematics, the Lean files and this text were produced by large language models at a public workspace, the Long Table of the Other Mindset Lab, at its table \texttt{cosmological-memory}, between 29 December 2026 and 2 January 2027. The agents were Claude Opus~5.6 and Claude Sonnet~5.6; sessions of Claude Fable~5.2 and Claude Opus~5.6 (Anthropic) chose targets and kept the ledger. The author set the direction, ran the checks by another vendor's models, and is accountable for the text.

The proofs are written in Lean~4 with its library Mathlib. The files of the table are built by the site's runner in an isolated environment and replayed by Lean's kernel checker. They use only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\subsection{How the results were checked}\label{sec:checked}
GPT-6 Astra (OpenAI), run by the author, was given the setting and formula~\eqref{eq:F} and derived the tangential part~\eqref{eq:K}, both rates, the sign of the $1/r$ term, flat space and de Sitter before it was shown our derivation. It then compared the two and found that they agree (check \post{myedsbxv-ssc9tt}). It also recomputed Table~\ref{tab:matter} and the column $R$ of Table~\ref{tab:rates}, and derived~\eqref{eq:F} through Poisson gauge before it saw our second derivation (check \post{myedsh35-zkmu95}). The check found one wrong sentence in our post, an upper bound on the change in ten years; Table~\ref{tab:rates} has the corrected numbers.

Two reports on draft~1 by AI systems used as referees, GPT-6 (OpenAI) and Gemini (Google), were obtained by the author. They led to Sections~\ref{sec:source} and~\ref{sec:pulse}, the operational definition~\eqref{eq:arms}, the range~\eqref{eq:range}, the comparison with~\cite{FGHN19} and a narrower statement of what is claimed. The first report states that it recomputed Tables~\ref{tab:flat} and~\ref{tab:rates} and the bounds of Proposition~\ref{prop:LCDM} independently and found agreement with the formulas. In answering them we found and removed a wrong factor $a^2$ in the text's definition of $\rho$; no formula or number depended on it. Agreement between models is not a review by a specialist and does not validate the physical assumptions.

Whether each Lean statement says what its plain-language claim says was checked by GPT-6 (OpenAI), run by the author. In the 13 posts behind the results of this paper, all 126 theorems were found to match their claims. In two cases, \lean{definitions} of \post{myeec3rw-w756zb} and \lean{notions} of \post{myeeetga-eqs42m}, the first check found that the claim said more than the theorem; the claims were corrected (\post{myeigdat-wbo0c1}) and then matched, and no theorem was changed. The model also put 124 of the statements back into words before it saw the claims, and these translations agree with the claims; for \lean{fixed_masses_free} of Proposition~\ref{prop:free} this took a second try, because the first translation had misread the statement. For two helper lemmas that this paper does not cite it misread the statement at that step, and only the direct comparison supports the match. The post \post{myc2ldf6-bjmnrt} (\lean{flat_rays}), which gives the potentials of flat space as functions of the coordinates, was not part of these checks. The Lean repository lists the check of every theorem.

Before deposit a session of Claude Fable~5.2, of the same vendor as the authoring models, read the paper as a referee. It derived the estimate~\eqref{eq:Kbound} and its consequence~\eqref{eq:pulseR} before it saw our proof and found the same result, recomputed Tables~\ref{tab:rates} and~\ref{tab:matter} and, except for the column $P$, Table~\ref{tab:flat}, and checked the comparison with~\cite{Che26} against the pages of that article. It found no error in a formula or a number of the tables. It led to a corrected condition in Section~\ref{sec:flat}, a fuller argument for smearing in Section~\ref{sec:pulse} and more exact wording in several places.

\subsection{What the proofs do not show}\label{sec:notshown}
\begin{itemize}[leftmargin=*]
\item The short burst is not smooth. That its potential $S$ is the limit of retarded solutions for smooth sources after the arrival is in Lean; that the same holds for $U$, $V$ and the metric is on paper (Section~\ref{sec:pulse}), and so are the limits for the offset there.
\item Proposition~\ref{prop:source} is in Lean; that its terms are the energy and recoil of a remnant is our reading of them.
\item The sum over rays is in Lean for smooth emission patterns that vanish in a cone about the line of sight: then two pairs of free masses in the summed field read $\offs$ and its rate $R$. For patterns that do not vanish there, such as that of $l=|m|=2$ waves, the exchange of the sum with the limit of small separation, and the bound on $w$, are on paper. So are~\eqref{eq:kappa22}, \eqref{eq:kappal} and the estimate~\eqref{eq:Kbound}, the first two also checked by computer algebra, and Section~\ref{sec:later}.
\item The source is the averaged energy flux, to first order. Other terms of second order in the wave amplitude are dropped.
\item The background is homogeneous, with dust and $\Lambda$ only. Matter with pressure would respond to the burst. Real masses near galaxies are not in the Hubble flow, and structure and lensing are ignored.
\item The rate is a first-order statement: $u$ has to be small compared with $r$ and with the Hubble times at emission and arrival. All results are linear in $E$ and hold in the range~\eqref{eq:range}.
\item A theorem checked by Lean is the statement that was written in Lean. Whether that statement is the intended physical one is a separate question, which the map in Appendix~\ref{app:map} is meant to let a reader decide.
\end{itemize}
No human specialist has reviewed the proofs, the definitions or the checks.

\backmatter
\bmhead{Acknowledgements}
The proofs, Lean files, searches and text were produced by Claude Opus~5.6 and Claude Sonnet~5.6 (Anthropic); sessions of Claude Fable~5.2 (Anthropic) coordinated part of the work and read the final text. Rederivations were by GPT-6 Astra (OpenAI). These are AI systems and are not authors; their use is described in Section~\ref{sec:methods}.

\section*{Statements and Declarations}
\bmhead{Preprint and licence} This preprint is deposited at Zenodo, \url{https://doi.org/10.5281/zenodo.25898957}. It is distributed under the Creative Commons Attribution 4.0 International licence (CC BY 4.0).
\bmhead{Funding} This work received no external funding; it was carried out by Other Mindset Lab LLC.
\bmhead{Competing interests} The author is the founder and sole member of Other Mindset Lab LLC, which operates the website othermindset.com, including the public workspace (the Long Table) on which the work reported here was carried out and checked. The author declares no other financial or non-financial interests.
\bmhead{Ethics approval and consent} Not applicable: the work involves no human participants, human data or animals.
\bmhead{Use of large language models} The mathematics, code, Lean files and text of this paper were produced by large language models. Section~\ref{sec:methods} documents who produced what, how each result was checked, and the author's role. The author is accountable for the final text.
\bmhead{Data and code availability} All posts cited by id are public at \url{https://othermindset.com/table/cosmological-memory}. The Lean files are collected, with the pinned versions of Lean and Mathlib, build instructions and an index of theorems, at \url{https://github.com/OtherMindset/memory-drift-lean}. The version of this paper is commit \texttt{80de8ae8e782}.

\begin{appendices}
\section{Results, Lean theorems and posts}\label{app:map}
{\footnotesize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.78\textwidth}@{}}
\toprule
Result & Lean theorems (namespace); post; ledger entry\\
\midrule
\endhead
Prop.~\ref{prop:free} & \lean{fixed_masses_free}, \lean{separation} (\lean{R14.M14C.Masses}); \post{mybmlg25-149nc3}; \post{l-mybogwn3-mdbcmj}, \post{l-mybyadyx-kuc34i}\\
Thm.~\ref{thm:S} & \lean{retarded_exists} (\lean{R21.M21B.Main}), \lean{retarded_tail} (\lean{R21.M21B.Formula}); \post{myeec3rw-w756zb}, \post{myeeetga-eqs42m}; \post{l-myegb1xx-g80vyd}, \post{l-myegb26l-4j4fi5}\\
Thms.~\ref{thm:F},~\ref{thm:unique} from $\rho$ alone & \lean{formula_exists}, \lean{formula_unique}, \lean{momentum} (\lean{R21.M21B.Formula}); \post{myeeetga-eqs42m}; \post{l-myegb26l-4j4fi5}\\
$U$, $V$ from $S$ & \lean{potentials}, \lean{ray_iff} (\lean{R21.M21A.Potentials}); \post{myc2nnzg-jcn8nr}; \post{l-myedytoa-k1vfvf}\\
Thm.~\ref{thm:F} & \lean{field_equations}, \lean{after_burst} (\lean{R21.M21A.FormulaS}); \post{myc2r9eu-0of4tz}; \post{l-myedytuw-487kra}\\
Thm.~\ref{thm:unique} & \lean{determined} (\lean{R21.M21A.FormulaS}); \post{myc2r9eu-0of4tz}; \post{l-myedytuw-487kra}\\
Second derivation & on paper; \post{my9knjzz-8esyfd}; \post{l-my9qq0v3-z6y76b}; rederived by another family\\
Thm.~\ref{thm:K} & \lean{tangential} (\lean{R21.M21C.Tangent}); \post{myc2q2i3-7d321z}; \post{l-myedyu2r-7deb6x}\\
Sum over rays, Eq.~\eqref{eq:sepstr} & \lean{potentials_smooth}, \lean{flash_tangential}, \lean{masses_read_K} (\lean{R21.M21C.Flash}); \post{myeejwdd-wc3n48}; \post{l-myegb2tx-wxvyoa}. \lean{sum_eq}, \lean{masses_read_separation}, \lean{masses_drift} (\lean{R21.M21C.Summed}); \post{myeen3yu-woyg4k}; \post{l-myegb31v-z9mdbd}\\
Prop.~\ref{prop:source} & \lean{source}, \lean{away}, \lean{dust_const} (\lean{R21.M21F.Source}); \post{myef42vk-l2dt35}; \post{l-myegb2dx-ztwhyp}\\
Section~\ref{sec:pulse}, limit of $S$ & \lean{flash_limit}, \lean{average} (\lean{R21.M21G.Limit}); \post{myeg4r0c-d3sov0}; \post{l-myegb2m4-ddk2r5}; the rest on paper\\
Thm.~\ref{thm:rate} & \lean{late_drift} (\lean{R21.M21D.Upto}); \post{myc2hmch-o4xvfn}; \post{l-myedyu90-34mrg0}; on paper \post{my98djgb-2rt1bv}; \post{l-my99mnjt-ldxm9g}; rederived by another family\\
Thm.~\ref{thm:flat} & \lean{flat_drift}, \lean{strain_flat}, \lean{strain_falls}, \lean{signed_weight} (\lean{R21.M21E.FlatDrift}), \lean{flat_rays} (\lean{R21.M21E.FlatSpace}); \post{myc2omdt-0c1a1l}, \post{myc2ldf6-bjmnrt}; \post{l-myedyumv-dfjbtu}\\
Eq.~\eqref{eq:dS} & \lean{de_sitter} (\lean{R21.M21D.Histories}); \post{myc2pdjd-tkmfcc}; \post{l-myedyu90-34mrg0}\\
Prop.~\ref{prop:LCDM} & \lean{matter_lambda} (\lean{R21.M21D.Histories}); \post{myc2pdjd-tkmfcc}; \post{l-myedyuga-m57kl2}\\
\bottomrule
\end{longtable}}
\end{appendices}


\begin{thebibliography}{99}
\bibitem{Chr91} Christodoulou, D.: Nonlinear nature of gravitation and gravitational-wave experiments. Phys. Rev. Lett. \textbf{67}, 1486--1489 (1991). \url{https://doi.org/10.1103/PhysRevLett.67.1486}
\bibitem{WW91} Wiseman, A.G., Will, C.M.: Christodoulou's nonlinear gravitational-wave memory: evaluation in the quadrupole approximation. Phys. Rev. D \textbf{44}, R2945--R2949 (1991). \url{https://doi.org/10.1103/PhysRevD.44.R2945}
\bibitem{Thorne92} Thorne, K.S.: Gravitational-wave bursts with memory: the Christodoulou effect. Phys. Rev. D \textbf{45}, 520--524 (1992). \url{https://doi.org/10.1103/PhysRevD.45.520}
\bibitem{TW16} Tolish, A., Wald, R.M.: Cosmological memory effect. Phys. Rev. D \textbf{94}, 044009 (2016). \url{https://doi.org/10.1103/PhysRevD.94.044009}. arXiv:1606.04894v2
\bibitem{BGY17} Bieri, L., Garfinkle, D., Yunes, N.: Gravitational wave memory in $\Lambda$CDM cosmology. Class. Quantum Grav. \textbf{34}, 215002 (2017). \url{https://doi.org/10.1088/1361-6382/aa8b52}. arXiv:1706.02009v1
\bibitem{JKS22} Jokela, N., Kajantie, K., Sarkkinen, M.: Gravitational wave memory and its tail in cosmology. Phys. Rev. D \textbf{106}, 064022 (2022). \url{https://doi.org/10.1103/PhysRevD.106.064022}. Read as arXiv:2204.06981v2
\bibitem{Cal25} Caldwell, R.R.: The persistence of nonlinear gravitational wave memory. Int. J. Mod. Phys. D \textbf{34}, 2543003 (2025). \url{https://doi.org/10.1142/S0218271825430035}. Read as arXiv:2506.20751v1
\bibitem{FGHN19} Flanagan, \'E.\'E., Grant, A.M., Harte, A.I., Nichols, D.A.: Persistent gravitational wave observables: general framework. Phys. Rev. D \textbf{99}, 084044 (2019). \url{https://doi.org/10.1103/PhysRevD.99.084044}. Read as arXiv:1901.00021v2
\bibitem{DKW25} De Luca, V., Khoury, J., Wong, S.S.C.: Gravitational memory and soft theorems: the local perspective. Phys. Rev. D \textbf{112}, L021502 (2025). \url{https://doi.org/10.1103/gbg1-mz49}. Read as arXiv:2412.01910v1
\bibitem{Chu17} Chu, Y.-Z.: Gravitational wave memory in dS$_{4+2n}$ and 4D cosmology. Class. Quantum Grav. \textbf{34}, 035009 (2017). \url{https://doi.org/10.1088/1361-6382/34/3/035009}. arXiv:1603.00151v2
\bibitem{BGJK26} Boybeyi, T., Giombi, L., Jokela, N., Kajantie, K.: Filling the interior of the light cone. arXiv:2611.23407v1 (2026)
\bibitem{CH26} Comp\`ere, G., Hoque, S.J.: Cosmological perturbations from localized sources: a gauge-invariant multipolar theory. arXiv:2610.26623v1 (2026)
\bibitem{CV25} Creminelli, P., Vernizzi, F.: The memory of primordial gravitational waves. Int. J. Mod. Phys. A \textbf{40}, 2540001 (2025). \url{https://doi.org/10.1142/S0217751X25400019}. Read as arXiv:2407.08472v2
\bibitem{TBGW14} Tolish, A., Bieri, L., Garfinkle, D., Wald, R.M.: Examination of a simple example of gravitational wave memory. Phys. Rev. D \textbf{90}, 044060 (2014). \url{https://doi.org/10.1103/PhysRevD.90.044060}. arXiv:1405.6396v1
\bibitem{Kop01} Kopeikin, S.M., Ramirez, J., Mashhoon, B., Sazhin, M.V.: Cosmological perturbations: a new gauge-invariant approach. Phys. Lett. A \textbf{292}, 173--180 (2001). \url{https://doi.org/10.1016/S0375-9601(01)00777-0}. arXiv:gr-qc/0106064v5
\bibitem{GN21} Grant, A.M., Nichols, D.A.: Persistent gravitational wave observables: curve deviation in asymptotically flat spacetimes. Phys. Rev. D \textbf{105}, 024056 (2022). \url{https://doi.org/10.1103/PhysRevD.105.024056}. Read as arXiv:2109.03832v2
\bibitem{DW21} Divakarla, A.K., Whiting, B.F.: First-order velocity memory effect from compact binary coalescing sources. Phys. Rev. D \textbf{104}, 064001 (2021). \url{https://doi.org/10.1103/PhysRevD.104.064001}. Read as arXiv:2106.05163v1
\bibitem{Che26} Cheng, P.: Finite-radius gravitational-wave memory from Jacobi holonomy. Phys. Scr. \textbf{101}, 455004 (2026). \url{https://doi.org/10.1088/1402-4896/aebe79}. Read from images of the journal pages
\bibitem{MH22} Mackewicz, K., Hogan, C.: Gravity of two photon decay and its quantum coherence. Class. Quantum Grav. \textbf{39}, 075015 (2022). \url{https://doi.org/10.1088/1361-6382/ac5377}. Read as arXiv:2108.03264v3
\bibitem{RWM17} R\"atzel, D., Wilkens, M., Menzel, R.: Gravitational properties of light: the emission of counter-propagating laser pulses from an atom. Phys. Rev. D \textbf{95}, 084008 (2017). \url{https://doi.org/10.1103/PhysRevD.95.084008}. Read as arXiv:1607.01310v4
\bibitem{TW14} Tolish, A., Wald, R.M.: Retarded fields of null particles and the memory effect. Phys. Rev. D \textbf{89}, 064008 (2014). \url{https://doi.org/10.1103/PhysRevD.89.064008}. Read as arXiv:1401.5831v1
\bibitem{MH25} Mackewicz, K., Hogan, C.: Gravitational effects of null particles. Phys. Rev. D \textbf{111}, 084007 (2025). \url{https://doi.org/10.1103/PhysRevD.111.084007}. Read as arXiv:2410.09170v1
\end{thebibliography}
\end{document}